\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage{url}

\newcommand{\AuthorName}{Guanglei}
\newcommand{\AuthorAffiliation}{Independent researcher}
\newcommand{\AuthorEmail}{glle24@m.fudan.edu.cn}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={An integer divisibility in Sun's Conjecture 30}}

\title{An integer divisibility in Sun's Conjecture 30}
\author{\AuthorName\\[2pt]
 \small \AuthorAffiliation\\
 \small \texttt{\expandafter\detokenize\expandafter{\AuthorEmail}}}
\date{2 January 2027}

\begin{document}
\maketitle
\begin{abstract}
We prove that, for every integer $n>1$, the sum
$\sum_{k=0}^{n-1}(28k^2+18k+3)\binom{2k}{k}^4\binom{3k}{k}(-64)^{n-1-k}$
is divisible by $(2n+1)n^2\binom{2n}{n}^2$.
This is the divisibility assertion in Conjecture~8(ii) of Z.-W.~Sun
(2013), restated in 2019 as the third assertion of his Conjecture~30.
A finite WZ identity writes the quotient by $n^2\binom{2n}{n}^2$ as an
explicit sum of $n$ binomial terms. The remaining factor $2n+1$ need not
divide these terms one at a time. It divides their sum: neighbouring
terms cancel in pairs, the other terms are divisible one at a time, and
at the prime three the coefficient three of the identity supplies the
missing factor three for the first term.
The prime two is settled by counting binary digits.
\end{abstract}

\section{Introduction}\label{sec:intro}
For $k\ge0$ and $n\ge1$ put
\[
 C_k=\binom{2k}{k},\qquad Q_k=C_k^4\binom{3k}{k},\qquad
 P(k)=28k^2+18k+3,
\]
\[
 S_n=\sum_{k=0}^{n-1}P(k)Q_k(-64)^{n-1-k},\qquad
 D_n=(2n+1)n^2 C_n^2 .
\]
Here $C_k$ is the central binomial coefficient, not the Catalan number,
and $C_0=Q_0=1$.
In April 2010 Z.-W.~Sun conjectured that $D_n$ divides $S_n$ for every
integer $n>1$. This is the divisibility assertion in Conjecture~8(ii)
of \cite[p.~5]{Sun2013}, and it
is the third assertion of Conjecture~30 in the collection
\cite[p.~26]{Sun2019}, where it is printed with a second label ``(ii)''
and called part~(iii) in Remark~30. In the earlier version arXiv:1004.4623v4 it is the first formula in
Conjecture~1.4(ii). We prove this divisibility.

\begin{theorem}\label{thm:main}
For every integer $n>1$,
\begin{equation}\label{eq:main}
 (2n+1)n^2\binom{2n}{n}^{\!2}\ \bigm|\
 \sum_{k=0}^{n-1}(28k^2+18k+3)
       \binom{2k}{k}^{\!4}\binom{3k}{k}(-64)^{n-1-k}.
\end{equation}
\end{theorem}

For every length $n>1$, divisibilities of this type are known for other
sums.
Mao and Zhang \cite[Theorem~1.1]{MaoZhang2019} proved that
$2n\binom{2n}{n}$ divides
$\sum_{k<n}(3k+1)\binom{2k}{k}^3 16^{n-1-k}$.
B.~Y.~Sun \cite[Theorems~1.3 and~1.4]{BYSun2017} proved that
$2n^2\binom{2n}{n}^2$ divides two similar sums, built from
$\binom{2k}{k}^5(-4096)^{n-1-k}$ and from
$\binom{2k}{k}^4\binom{4k}{2k}65536^{\,n-1-k}$.
For the summand in \eqref{eq:main}, Feng and Hou
\cite[Theorem~1.2, (5)]{FengHou2025} proved that $S_p$ is divisible
by $p^2$ for every odd prime~$p$. Theorem~\ref{thm:main} treats every
length $n>1$, and its divisor contains the factor $2n+1$.

\paragraph{Idea of the proof.}
A finite WZ identity (Lemma~\ref{lem:finite}) writes $S_n/(n^2C_n^2)$ as
a sum of $n$ explicit binomial terms whose denominators are powers of
two. For odd primes this gives the factor $n^2C_n^2$ at once.
The factor $2n+1$ is harder, because it need not divide the terms one
at a time. For $n=7$, for example, there are two neighbouring terms that are
both prime to~$5$, although $5$ divides $2n+1=15$. The terms cancel in
neighbouring pairs. Let $p^e$ be the exact power of an odd prime $p$ in
$2n+1$, and index the terms by $n\le j\le 2n-1$. A term with
$j\not\equiv0,1\pmod p$ is divisible by $p^e$. If $p\mid j$, then the sum
of the terms $j$ and $j+1$ is divisible by $p^e$. For $p=3$ the first
index $j=n$ is congruent to $1$ modulo $3$, and its partner $n-1$ lies
outside the range; it is the only such index. The term $j=n$ is divisible
by $3^{e-1}$, and the identity supplies the missing factor through its
coefficient $3/16$.

\paragraph{Concurrent work.}
The proof in this paper was found and written down on 29~November 2026
and has not been public until now. While checking the literature on 1~January 2027 we
found that the same divisibility had meanwhile appeared in a preprint of
S.~Pineda Montoya and V.~Menđušić \cite[Theorem~D]{PMM2026},
made public on 28~December 2026. Our work was done independently, and
the proof was complete before that preprint appeared. The present text
is a revision of our version of 29~November, made on 1 and
2~January 2027 as described under ``Methodology and provenance'', and it
does not use the preprint. Finding it is the reason why we make our own
work public now, and we record it here so that readers can find the other
proof as well. The
log of our work is among the ancillary files.

\paragraph{Organization and notation.}
Section~\ref{sec:finite} proves the finite identity,
Section~\ref{sec:odd} treats the factor $2n+1$, Section~\ref{sec:two}
treats the prime two, and Section~\ref{sec:completion} combines the
results. Section~\ref{sec:checks} describes exact computer checks.
We write $v_p$ for the $p$-adic valuation with $v_p(p)=1$ and
$v_p(0)=+\infty$, and $\mathbb Z[1/2]$ for the ring of rational numbers
whose denominator is a power of two.

\section{A finite identity}\label{sec:finite}
\begin{lemma}\label{lem:finite}
For every positive integer $n$,
\begin{equation}\label{eq:finite}
 \frac{S_n}{n^2C_n^2}
 =\frac3{16}\sum_{k=0}^{n-1}\frac{(-1)^k}{4^k}
    \binom{3n+k-1}{2n+2k}\binom{2n+2k}{n+k}^{\!2}.
\end{equation}
\end{lemma}
\begin{proof}
For $t\ge1$ and $0\le k\le t$ define
\begin{align*}
 a(t,k)&=28t^3+28t^2k+18t^2+8tk^2+12tk+3t+2k^2+k,\\
 b(t,k)&=\frac{(-1)^{t+k}(3t+k-1)!\,(2t+2k)!\,(2t)!^2}
 {2^{6t+2k}(t-k)!\,(t+k)!^4\,t!^4},\\
 F(t,k)&=t^2(t-k)\,b(t,k),\qquad G(t,k)=\tfrac14\,a(t,k)\,b(t,k).
\end{align*}
Put $F(t,k)=G(t,k)=0$ for $k>t\ge1$. For $t=0$ put $F(0,k)=0$ for all
$k\ge0$, $G(0,0)=1/4$, and $G(0,k)=0$ for $k>0$.
We claim that
\begin{equation}\label{eq:wz}
 F(t+1,k)-F(t,k)=G(t,k+1)-G(t,k)
\end{equation}
for all integers $t,k\ge0$.

\emph{Interior points: $t\ge1$ and $0\le k\le t-1$.}
Here $b(t,k)$, $b(t+1,k)$ and $b(t,k+1)$ are all given by the formula
above, $b(t,k)\ne0$, and cancellation of factorials gives
\begin{align}
 \frac{b(t+1,k)}{b(t,k)}
 &=-\frac{(3t+k)(3t+k+1)(3t+k+2)(2t+2k+1)(2t+1)^2}
 {8(t-k+1)(t+k+1)^3(t+1)^2},\label{eq:ratio-t}\\
 \frac{b(t,k+1)}{b(t,k)}
 &=-\frac{(3t+k)(2t+2k+1)(t-k)}{2(t+k+1)^3}.\notag
\end{align}
We insert these ratios in \eqref{eq:wz}, divide by $b(t,k)$, and multiply
by $-8(t+k+1)^3$. The relation becomes the polynomial identity
\begin{align*}
 &(3t+k)(3t+k+1)(3t+k+2)(2t+2k+1)(2t+1)^2
   +8t^2(t-k)(t+k+1)^3\\
 &\qquad=a(t,k+1)(3t+k)(2t+2k+1)(t-k)
       +2a(t,k)(t+k+1)^3 .
\end{align*}
Expansion of either side gives the same polynomial,
\begin{align*}
 &224t^6+448t^5k+288t^4k^2+64t^3k^3+564t^5+924t^4k+468t^3k^2
   +84t^2k^3+8tk^4\\
 &\quad+558t^4+712t^3k+280t^2k^2+48tk^3+2k^4
   +269t^3+253t^2k+79tk^2+7k^3\\
 &\quad+63t^2+42tk+7k^2+6t+2k .
\end{align*}

\emph{The diagonal $k=t\ge1$.}
Now $F(t,t)=0$ because of the factor $t-k$, and $G(t,t+1)=0$ by
definition, so \eqref{eq:wz} reads $F(t+1,t)=-G(t,t)$.
Formula \eqref{eq:ratio-t} remains valid at $k=t$ and gives
\[
 F(t+1,t)=(t+1)^2\,b(t+1,t)=-t(4t+1)^2\,b(t,t).
\]
Since $G(t,t)=\frac14a(t,t)b(t,t)$, the claim is
$a(t,t)=4t(4t+1)^2$, and indeed $a(t,t)=64t^3+32t^2+4t$.

\emph{The remaining points.}
For $k=t+1$ and $t\ge0$ we have $F(t+1,t+1)=0$ because of the factor
$t-k$ in the definition of $F$, and the other three values in
\eqref{eq:wz} are zero by definition. For $k\ge t+2$ all four values are
zero by definition. At $(t,k)=(0,0)$ the left side is
$F(1,0)=b(1,0)=-1/4$ and the right side is $-G(0,0)=-1/4$.
This proves \eqref{eq:wz} for all $t,k\ge0$.

\emph{Summation.}
Put $u_t=Q_t/(-64)^t$ and $T_n=\sum_{t=0}^{n-1}P(t)u_t$, so that
$S_n=(-64)^{n-1}T_n$. For $t\ge1$ we have $a(t,0)=tP(t)$ and
$b(t,0)=u_t/(3t)$. Hence $G(t,0)=P(t)u_t/12$, and this is also true at
$t=0$. We sum \eqref{eq:wz} over $0\le t,k\le n-1$. The left side
telescopes in $t$ and the right side telescopes in $k$. Because
$F(0,k)=0$ for all $k$, and $G(t,n)=0$ for $t<n$, we obtain
\[
 \sum_{k=0}^{n-1}F(n,k)=-\sum_{t=0}^{n-1}G(t,0)=-\frac{T_n}{12},
 \qquad\text{so}\qquad
 S_n=-12(-64)^{n-1}\sum_{k=0}^{n-1}F(n,k).
\]
For $0\le k<n$ the factorials cancel as follows:
\begin{align*}
 \frac{-12(-64)^{n-1}F(n,k)}{n^2C_n^2}
 &=\frac{3(-1)^k}{16\cdot4^k}\cdot
 \frac{(3n+k-1)!\,(2n+2k)!}{(n-k-1)!\,(n+k)!^4}\\
 &=\frac{3(-1)^k}{16\cdot4^k}
 \binom{3n+k-1}{2n+2k}\binom{2n+2k}{n+k}^{\!2}.
\end{align*}
All arguments of the factorials are nonnegative. This proves
\eqref{eq:finite}.
\end{proof}

\begin{remark}
The pair $(F,G)$ is the one printed by Feng and Hou in the proof of
their congruence~(5) \cite[pp.~11--13]{FengHou2025}, which concerns sums
of prime length modulo~$p^2$. The proof above verifies the pair directly,
including the boundary points, and uses no other result of that paper.
\end{remark}

\begin{corollary}\label{cor:odd}
For every positive integer $n$ we have
$S_n/(n^2C_n^2)\in\mathbb Z[1/2]$.
Equivalently, $v_p(S_n)\ge2v_p(n)+2v_p(C_n)$ for every odd prime $p$.
\end{corollary}
\begin{proof}
The products of binomial coefficients in \eqref{eq:finite} are integers,
and the denominators shown there are powers of two.
\end{proof}

\section{The factor \texorpdfstring{$2n+1$}{2n+1}}\label{sec:odd}
The next two lemmas prepare the proof of Theorem~\ref{thm:odd}, which
shows that the sum in \eqref{eq:finite} is divisible by $2n+1$ in
$\mathbb Z[1/2]$ after multiplication by three.
We use Legendre's formula
$v_p(N!)=\sum_{h\ge1}\lfloor N/p^h\rfloor$, which follows by counting
the multiples of $p^h$ among $1,\dots,N$ for each $h$.
For integers $r\ge0$ and $0\le j\le r$ put
\[
 B_r(j)=\binom{r+j}{2j}\binom{2j}{j}^{\!2}
       =\frac{(r+j)!\,(2j)!}{(r-j)!\,j!^4}.
\]

\begin{lemma}\label{lem:floors}
Let $q\ge2$ be an integer. For all integers $r$ and $j$ define
\[
 f_q(r,j)=\left\lfloor\frac{r+j}{q}\right\rfloor
 +\left\lfloor\frac{2j}{q}\right\rfloor
 -\left\lfloor\frac{r-j}{q}\right\rfloor
 -4\left\lfloor\frac j q\right\rfloor .
\]
Then $f_q(r,j)\ge0$. Suppose in addition that $q\ge3$ is odd and
$q\mid r+2$, and let $s$ be the least nonnegative residue of $j$
modulo~$q$. Then
\begin{equation}\label{eq:floor-cases}
 f_q(r,j)=
 \begin{cases}
 0,&s=0\text{ or }s=1,\\
 1,&2\le s\le(q-1)/2,\\
 2,&(q+1)/2\le s\le q-2,\\
 3,&s=q-1.
 \end{cases}
\end{equation}
For $q=3$ the second and third ranges are empty.
\end{lemma}
\begin{proof}
We have
\[
 f_q(r,j)=\left\{
 \left\lfloor\frac{r+j}{q}\right\rfloor
 -\left\lfloor\frac{r-j}{q}\right\rfloor
 -\left\lfloor\frac{2j}{q}\right\rfloor\right\}
 +2\left\{\left\lfloor\frac{2j}{q}\right\rfloor
                  -2\left\lfloor\frac j q\right\rfloor\right\}.
\]
Both brackets are nonnegative, because
$\lfloor x+y\rfloor\ge\lfloor x\rfloor+\lfloor y\rfloor$ for all real
$x,y$. This proves $f_q(r,j)\ge0$.

Now let $r=qL-2$ and $j=qU+s$ with $0\le s\le q-1$. The integers $L$ and
$U$ cancel, and
\[
 f_q(r,j)=\left\lfloor\frac{s-2}{q}\right\rfloor
          -\left\lfloor\frac{-s-2}{q}\right\rfloor
          +\left\lfloor\frac{2s}{q}\right\rfloor .
\]
For $s=0,1$ the first two floors are both $-1$ and the last one is zero.
For $2\le s\le q-2$ the first two floors are $0$ and $-1$, and the last
one is $0$ if $s\le(q-1)/2$ and $1$ if $s\ge(q+1)/2$.
For $s=q-1$ the three floors are $0$, $-2$ and $1$.
\end{proof}

\begin{lemma}\label{lem:pair}
Let $p$ be an odd prime, let $r\ge0$ be an integer, and let $e\ge1$
satisfy $p^e\mid r+2$. Put $\tau_j=(-1/4)^jB_r(j)$ for $0\le j\le r$.
\begin{enumerate}
\item[\textup{(a)}] If $j\not\equiv0,1\pmod p$, then $v_p(\tau_j)\ge e$.
\item[\textup{(b)}] If $1\le j<r$ and $p\mid j$, then
$v_p(\tau_j+\tau_{j+1})\ge e$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Legendre's formula,
\[
 v_p(\tau_j)=v_p(B_r(j))=\sum_{h\ge1}f_{p^h}(r,j),
\]
and by Lemma~\ref{lem:floors} every term of this sum is nonnegative,
including the terms with $h>e$.

(a) If $j\not\equiv0,1\pmod p$, then the residue of $j$ modulo $p^h$ is
neither zero nor one for every $h\ge1$. For $1\le h\le e$ we have
$p^h\mid r+2$, so \eqref{eq:floor-cases} applies with $q=p^h$ and gives
$f_{p^h}(r,j)\ge1$. Hence $v_p(\tau_j)\ge e$.

(b) Let $p\mid j$ and put $\beta=\min\{e,v_p(j)\}$.
For $\beta<h\le e$ the residue of $j$ modulo $p^h$ is not zero, and it is
not one because $p\mid j$. As in (a) this gives
\begin{equation}\label{eq:single-bound}
 v_p(\tau_j)\ge e-\beta .
\end{equation}
Cancellation of factorials yields
\[
 \frac{\tau_{j+1}}{\tau_j}
   =-\frac{(r+j+1)(r-j)(2j+1)}{2(j+1)^3}.
\]
Both sides of
\[
 2(j+1)^3-(r+j+1)(r-j)(2j+1)
 =j(4j^2+9j+3)-(r+2)(r-1)(2j+1)
\]
are equal to $4j^3+9j^2+7j+2-(2j+1)(r^2+r)$. Consequently
\begin{equation}\label{eq:pair-factorization}
 \tau_j+\tau_{j+1}
 =\tau_j\cdot\frac{j(4j^2+9j+3)-(r+2)(r-1)(2j+1)}{2(j+1)^3}.
\end{equation}
Since $p^\beta$ divides both $j$ and $r+2$, it divides the numerator.
The denominator $2(j+1)^3$ is prime to $p$. Together with
\eqref{eq:single-bound} this proves $v_p(\tau_j+\tau_{j+1})\ge e$.
\end{proof}

\begin{theorem}\label{thm:odd}
For every integer $n\ge1$ put
\begin{equation}\label{eq:upper-half}
 H_n=\sum_{j=n}^{2n-1}\left(-\frac14\right)^{\!j}
       \binom{2n+j-1}{2j}\binom{2j}{j}^{\!2}.
\end{equation}
Then $3H_n/(2n+1)\in\mathbb Z[1/2]$.
\end{theorem}
\begin{proof}
Put $r=2n-1$, so that $r+2=2n+1$ and $H_n=\sum_{j=n}^{r}\tau_j$ in the
notation of Lemma~\ref{lem:pair}. Let $p$ be a prime divisor of $2n+1$
and let $e=v_p(2n+1)$. The prime $p$ is odd.
For every multiple $j$ of $p$ in the interval $[n,r]$ we pair $\tau_j$
with $\tau_{j+1}$. These pairs are disjoint. Since $r\equiv-2\pmod p$,
the index $r$ is not a multiple of $p$, so every pair lies in the
interval. By Lemma~\ref{lem:pair}(b) the sum of each pair has valuation
at least~$e$.

Let $p\ge5$. Then $n\equiv(p-1)/2\pmod p$, which is neither zero nor one.
An index $j\equiv1\pmod p$ in the interval is therefore larger than $n$,
and it is the partner of $j-1$. All indices outside the pairs are neither
zero nor one modulo $p$, and their terms have valuation at least $e$ by
Lemma~\ref{lem:pair}(a). Hence $v_p(H_n)\ge e$.

Let $p=3$. Then $n\equiv1\pmod3$. An index $j\equiv1\pmod3$ with $j>n$
satisfies $j-1\ge n$ and is the partner of $j-1$. So $j=n$ is the only
index congruent to one that has no partner, and all other terms are
covered as before. For $1\le h\le e$ the residue of $n$ modulo $3^h$ is
$(3^h-1)/2$, because $3^h\mid2n+1$. For $h=1$ this residue is one, and the
contribution in \eqref{eq:floor-cases} is zero. For $2\le h\le e$ it lies
in the second range of \eqref{eq:floor-cases}, and the contribution is
one. The contributions with $h>e$ are nonnegative. Therefore
$v_3(\tau_n)\ge e-1$, and $v_3(3H_n)\ge e$.

We have shown that $v_p(3H_n)\ge v_p(2n+1)$ for every prime divisor $p$
of $2n+1$. The denominator of $H_n$ is a power of two. Hence
$3H_n/(2n+1)\in\mathbb Z[1/2]$.
\end{proof}

\begin{remark}
The cancellation and the factor three are both needed in this argument.
For $n=7$ and $j=10$ we have $2n+1=15$ and $v_5(B_{13}(10))=0$, and also
$v_5(B_{13}(11))=0$, so the terms are not divisible by $2n+1$ one at a
time. For $n=4$ the sum
$\sum_{j=4}^{7}(-1/4)^{j-4}B_7(j)$ equals $270336=2^{13}\cdot3\cdot11$,
which is divisible by three but not by $2n+1=9$.
\end{remark}

\section{The prime two}\label{sec:two}
For an integer $\ell\ge0$ let $s_2(\ell)$ be the number of ones in its
binary expansion. If $\ell=\sum_i\varepsilon_i2^i$ with
$\varepsilon_i\in\{0,1\}$, then Legendre's formula gives
\[
 v_2(\ell!)=\sum_i\varepsilon_i(2^i-1)=\ell-s_2(\ell).
\]
It follows that $v_2(C_\ell)=2s_2(\ell)-s_2(2\ell)=s_2(\ell)$ and that,
for integers $x,y\ge0$,
\[
 s_2(x)+s_2(y)-s_2(x+y)=v_2\!\left(\binom{x+y}{x}\right)\ge0 .
\]

\begin{lemma}\label{lem:two}
Let $n>1$. Every summand $P(k)Q_k(-64)^{n-1-k}$ of $S_n$, $0\le k<n$,
is divisible by $2^{2+2s_2(n-1)}$, and
$v_2(D_n)=2+2s_2(n-1)$.
\end{lemma}
\begin{proof}
The binary expansion of $n$ ends in a one followed by $v_2(n)$ zeros.
In $n-1$ these digits are replaced by a zero followed by $v_2(n)$ ones.
Hence $s_2(n-1)=s_2(n)-1+v_2(n)$. Since $2n+1$ is odd,
\[
 v_2(D_n)=2v_2(n)+2v_2(C_n)=2v_2(n)+2s_2(n)=2+2s_2(n-1).
\]

Put $d=n-1-k$. Then $s_2(n-1)\le s_2(k)+s_2(d)\le s_2(k)+d$. The numbers
$P(k)$ and $\binom{3k}{k}$ are integers, so the valuation of the $k$th
summand is at least
\[
 6d+4s_2(k)\ \ge\ 2s_2(n-1)+4d+2s_2(k).
\]
If $d\ge1$, then $4d+2s_2(k)\ge4$. If $d=0$, then $k=n-1\ge1$ and
$4d+2s_2(k)\ge2$. In both cases the bound is at least $2+2s_2(n-1)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:completion}
The substitution $j=n+k$ in Lemma~\ref{lem:finite} gives the exact
identity
\begin{equation}\label{eq:quotient}
 \frac{S_n}{D_n}=\frac{(-4)^n}{16}\cdot\frac{3H_n}{2n+1}
 \qquad(n\ge1).
\end{equation}
By Theorem~\ref{thm:odd} the right side lies in $\mathbb Z[1/2]$.
Hence $v_p(S_n/D_n)\ge0$ for every odd prime $p$. This includes the
primes that divide both $2n+1$ and $nC_n$, because \eqref{eq:quotient}
is an identity for the full divisor $D_n$ and no coprimality is used.
For $n>1$, Lemma~\ref{lem:two} gives $v_2(S_n)\ge v_2(D_n)$.
So $S_n/D_n$ has nonnegative valuation at every prime, and it is an
integer. This proves Theorem~\ref{thm:main}. \qed

\begin{remark}
For $n=1$ we have $S_1=3$ and $D_1=12$, so the condition $n>1$ is
necessary. Identity \eqref{eq:quotient} and the argument for odd primes
hold for $n=1$ as well. Only the last step at the prime two needs $n>1$.
\end{remark}

\section{Exact checks}\label{sec:checks}
The proof above is complete without computation. The ancillary files
contain three programs that repeat the finite algebra and test the
statements in exact arithmetic. They use only the standard library of
Python~3.
\begin{itemize}
\item \path{wz_certificates.py} expands the polynomial identity in the
proof of Lemma~\ref{lem:finite} in $\mathbb Z[t,k]$. It checks
\eqref{eq:wz} for $0\le t\le40$ and $0\le k\le t+3$, and \eqref{eq:finite}
for $n\le100$.
\item \path{valuation_check.py} expands the identity before
\eqref{eq:pair-factorization} in $\mathbb Z[r,j]$. It checks
Lemma~\ref{lem:floors} for $q\le1001$ in the table and for $q\le40$ in the
general inequality, every pair and every unpaired term of
Theorem~\ref{thm:odd} for $n\le240$, and the valuation of every summand in
Lemma~\ref{lem:two} for $n\le400$.
\item \path{check_target.py} checks Theorem~\ref{thm:main} for
$2\le n\le1500$. The first quotients $S_n/D_n$ are $3$, $111$, $5632$ and
$341367$ for $n=2,3,4,5$.
\end{itemize}
Each program also contains altered statements that must fail. For example,
$S_2=2160$ and $D_2=720$, while $2160$ is not divisible by $1008$ or by
$1440$, the divisors obtained from $D_2$ when $2n+1$ is replaced by $2n+3$
and when $n^2$ is replaced by~$n^3$.

\section*{Methodology and provenance}
The author set the project, which is to prove conjectures from Sun's
collection, and directed it. The planning, the mathematics and the text
were produced by AI models. Claude Opus~5.5 (Anthropic) selected and
prepared the task. GPT-6 Astra Pro (OpenAI) found the proof and wrote the
first version on 29~November 2026. Two other sessions then checked every
line without access to the notes of that session and wrote their own test
programs. They used Claude Fable~5.2 (Anthropic) on 29~December 2026 and
GPT-6 (OpenAI) on 1~January 2027, and both found the proof correct.
Two further sessions, one with GPT-6 (OpenAI) and one with Claude
Fable~5.2 (Anthropic), read the revised text on 2~January 2027 and found
no error in the mathematics. The present version takes the comments of
all four sessions into account; it was edited with Claude Opus~5.6
(Anthropic) on 1~January and with Claude Opus~5.5 (Anthropic) on
2~January 2027.
The checking session of 1~January 2027 came across \cite{PMM2026} and used
an argument from it as a cross-check in its own report. That argument is
not used in this paper.

All checks so far were made by AI models. The author has not verified the
proof line by line, and it has not been reviewed by another mathematician.
Comments and corrections are welcome.

The ancillary file \path{work_log.csv} lists the sessions with their
dates and the SHA-256 digests of their original output files. The dates
are those of our own records.

\end{document}